\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Connected systems of $d+2$ segments]{The largest convex hull of a connected\\ system of $d+2$ segments}
\begin{abstract}
Given $d+2$ positive lengths in dimension $d$, we show that an injective
convex polygonal arc maximizes the volume of the convex hull among all
connected arrangements of the segments. This proves the first case beyond
the range of Gori's theorem. The main observation is that a signing and
ordering of the columns of any matrix of corank two makes its maximal
minors have one weak sign. We obtain an exact variational formula for
arbitrary lengths and construct maximizing directions by orthogonal
projection. For unit lengths the maximum is
$(1+2/d)^{d/2}\cot(\pi/(2d+4))/d!$. We also determine the precise range
in which the universal signing argument applies.
\end{abstract}
\maketitle

\section{The problem}

Let $n\ge d\ge2$ and let $l_1,\ldots,l_n$ be positive real numbers.
We take $n$ closed segments in $\R^d$, one of each specified length
with repetitions counted. Their union must be connected. Write
$M_d(l)$ for the largest $d$-dimensional volume of its convex hull.
The segments may meet at interior points, and their directions are free.

Gori \cite{G} proved existence and asked in Conjecture 1.9 whether
one can always choose a maximizing system to be an injective nonnegative
convex polygonal curve. Here nonnegative convexity means that the
affine determinants of the successive vertices taken $d+1$ at a time
in increasing order are nonnegative, with at least one positive.
In the plane the problem has a solution by an arc inscribed in a
semicircle. Gori proved the assertion for $n=d$ and $n=d+1$ in every
dimension. \cite[Section II.4]{K} records the question starting at
$n=d+2$. Our first result concerns exactly this boundary.

\begin{theorem}\label{main}
For $n=d+2$ and any positive lengths, Gori's conjecture holds.
More precisely, for every spanning list of $n$ nonzero vectors
$a_i$ in $\R^d$, a polygonal arc obtained by reordering and reversing
some of the vectors is injective and convex, and its hull has volume
\[
 \frac{1}{d!}\sum_{|I|=d}|\det A_I|,\qquad A=[a_1\ \cdots\ a_n].
\]
A common reflection is allowed to fix the orientation.
\end{theorem}

Throughout, $A_I$ takes the columns in increasing order. The assertion
for a fixed list of directions is useful because Gori's upper bound
\cite[Theorem 1.4]{G} is exactly the displayed expression for
\emph{every} connected placement of those vectors. Thus even the
choice of a branching pattern can be dispensed with before optimizing
over directions.

\begin{theorem}\label{value}
Let $n=d+2$. For $r_i>0$ define $\lambda(r)>0$ by
\begin{equation}\label{angle}
 \sum_{i=1}^n\arctan(r_i^2/\lambda)=\pi/2.
\end{equation}
Then
\begin{equation}\label{formula}
 d!\,M_d(l)=
 \min_{\sum l_i^2r_i^2=d,\ r_i>0}\frac{\lambda(r)}{\prod_i r_i}.
\end{equation}
In particular, for $l_i=L$ one has
\[
 M_d(l)=\frac{L^d}{d!}\left(\frac{n}{d}\right)^{d/2}
 \cot\frac{\pi}{2n}.
\]
\end{theorem}

The minimum uses only scalar variables. Section~\ref{construction}
gives the segments themselves from any minimizing tuple. The
equal-length case also follows by combining Theorem~\ref{main} with
the convex polygonal extremum of Nudel'man \cite{N}. We include the
spectral argument because it treats unequal lengths in the same way.

\section{Complementary pairs}

\begin{lemma}\label{sign}
Let $A$ be a real $d$ by $d+2$ matrix. Its columns can be permuted
and individually multiplied by signs so that all maximal minors
are nonnegative or all are nonpositive.
\end{lemma}
\begin{proof}
Rank below $d$ is immediate. Otherwise complete $A$ to a nonsingular
square matrix $B$ by putting two rows above it. Write $g_i$ for the
$i$th row of the first two columns of $B^{-1}$, regarded as a plane
vector. If $i<j$, then
\begin{equation}\label{pair}
 \det A_{[n]\setminus\{i,j\}}
 =(-1)^{i+j-3}\det B\,\det(g_i,g_j).
\end{equation}
Indeed, replace the first two rows of $B$ by the coordinate rows
$e_i^t,e_j^t$. Expanding along them gives the left side with the
displayed sign. Multiplying the modified matrix on the right by
$B^{-1}$ leaves the last $d$ rows of the identity, so its determinant
after multiplication is $\det(g_i,g_j)$.

Negating a column of $B$ negates the corresponding row of $B^{-1}$,
and permuting the columns reorders these rows accordingly. We may
therefore put all nonzero $g_i$ in $x>0$ or on the positive vertical
ray, then order them by increasing slope with the vertical ray last.
Zero rows are harmless. Now all $\det(g_i,g_j)$ for $i<j$ are
nonnegative. Finally multiply column $i$ by $(-1)^i$. In
\eqref{pair} the plane determinant acquires $(-1)^{i+j}$, cancelling
the variation of the cofactor sign. The new determinant of $B$
is common to all the pairs.
\end{proof}

For clarity we give the geometric argument, including the case of
vanishing minors. It is the implication underlying Gori's
Theorem 1.5 and Proposition 4.1.

\begin{lemma}\label{arc}
Suppose $a_1,\ldots,a_n$ are nonzero, span $\R^d$, and all ordered
maximal minors are nonnegative. Then the path of partial sums from
the origin is injective and nonnegative convex.
\end{lemma}
\begin{proof}
An affine determinant of vertices at indices $i_0<\cdots<i_d$ equals
the determinant of the sums on the $d$ successive blocks
$(i_{k-1},i_k]$. By multilinearity every term is nonnegative.
Some term is positive for a suitable choice of blocks, since they
can be chosen to contain the members of a basis in order.

A repeated point would give a zero linear combination with strictly
positive coefficients on a nonempty interval of indices. On this
interval take the greedy basis in increasing order, retaining each
column that increases the rank. Let $b$ be the last retained index.
Extend the basis to a basis of the whole space using columns outside
the interval. In its ordered determinant allow the column in slot
$b$ to vary. This linear functional vanishes on all interval columns
before $b$, is positive at $b$, and is nonnegative on the later
interval columns, since no chosen index follows $b$ inside the interval.
It rules out the stated combination.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{sign} and reflect if necessary. Lemma~\ref{arc}
applies. The polygonal volume formula \cite[Theorem 1.3]{G} gives
the signed sum of the maximal minors divided by $d!$, hence the
claimed absolute sum. This sum has a maximum on the product of the
spheres of the prescribed radii. It is positive by choosing the
first $d$ vectors independent. Thus every maximizing list spans,
and the arc attains Gori's upper bound.
\end{proof}

\section{A weighted skew matrix}

For a positive tuple $r$ let $K(r)$ be skew symmetric with entries
$r_i r_j$ above the diagonal. We need two properties of this matrix.

\begin{lemma}\label{spectral}
The operator norm of $K(r)$ is the unique solution of \eqref{angle}.
It is a smooth symmetric function of the $r_i$. If $u,v$ are
orthonormal and $u^tK(r)v=\lambda(r)$, then
\begin{equation}\label{deriv}
 \frac{\partial\log\lambda}{\partial\log r_i}=u_i^2+v_i^2.
\end{equation}
\end{lemma}
\begin{proof}
For a positive $\mu$ write the eigenvalue equation
$Kz=\mathrm i\mu z$, with $\mathrm i^2=-1$. Set
$w_k=\sum_{j\ge k}r_jz_j-\sum_{j<k}r_jz_j$. Then
\[
 (\mathrm i\mu+r_k^2)z_k=r_kw_k,\qquad
 w_{k+1}=\frac{\mathrm i\mu-r_k^2}{\mathrm i\mu+r_k^2}w_k,\qquad
 w_{n+1}=-w_1.
\]
For a nonzero solution $w_1\ne0$. Conversely, starting with $w_1=1$
and satisfying the last condition gives an eigenvector, since
$w_k-w_{k+1}=2r_kz_k$ then gives $\sum r_kz_k=1$ by telescoping.
Each ratio has argument $2\arctan(r_k^2/\mu)$.
Their product is $-1$ precisely when the sum of these arguments is
an odd multiple of $\pi$. As $\mu$ decreases from infinity the
first such value occurs at \eqref{angle}. Skew symmetry gives the
norm assertion. Smoothness follows from the strictly negative
derivative in $\mu$, and symmetry is explicit.

Take a real unit vector $v$ maximizing $\|Kv\|$ and $u=Kv/\lambda$.
These vectors are orthonormal. Every maximizing pair satisfies
$Kv=\lambda u$ and $Ku=-\lambda v$ by equality in Cauchy--Schwarz.
Keeping such a pair fixed, $u^tK(s)v$ touches $\lambda(s)$ from
below at $s=r$. Their first derivatives agree. Differentiating $K$
in $\log r_i$ gives $E_iK+KE_i$, where $E_i$ projects onto the
$i$th axis. Substitution proves \eqref{deriv}.
\end{proof}

\begin{lemma}\label{weighted}
If $Q$ is a $d$ by $n$ matrix with orthonormal rows, $n=d+2$, then
\[
 \sum_{i<j}r_ir_j|\det Q_{[n]\setminus\{i,j\}}|\le\lambda(r).
\]
Equality holds when the rows of $Q$ form an orthonormal basis of
the orthogonal complement of a maximizing pair in Lemma~\ref{spectral}.
\end{lemma}
\begin{proof}
Complete $Q$ to an orthogonal matrix with first two rows $u^t,v^t$.
By \eqref{pair} the absolute minors are $|u_iv_j-u_jv_i|$.
Sign the coordinate pairs $(u_i,v_i)$ into a half-plane and
sort as in Lemma~\ref{sign}, permuting $r$ in the same order.
The new vectors $u',v'$ remain orthonormal, and the sum becomes
$(u')^t K(r')v'\le\lambda(r')=\lambda(r)$. For a maximizing pair
in the original order, the sum already dominates
$u^t K(r)v=\lambda(r)$ by the triangle inequality.
\end{proof}

\section{Attaining the minimum}\label{construction}

\begin{proof}[Proof of Theorem~\ref{value}]
Take a spanning list with matrix $A$ of the prescribed column norms.
Put $R=\operatorname{diag}(r_i)$ and $C=AR$. The positive matrix
$CC^t$ has trace $d$ under the constraint in \eqref{formula}, so
$\det(CC^t)\le1$. The rows of $Q=(CC^t)^{-1/2}C$ are orthonormal.
Scaling each minor and applying Lemma~\ref{weighted} gives
\[
 \sum_I|\det A_I|=
 \frac{\sqrt{\det(CC^t)}}{\prod r_i}
 \sum_{i<j} r_i r_j|\det Q_{[n]\setminus\{i,j\}}|
 \le\frac{\lambda(r)}{\prod r_i}.
\]
This proves the upper bound by Theorem~\ref{main}.

At the boundary of the constraint surface some $r_k$ tends to
zero. Choose distinct $i,j$ different from $k$. Since
$\lambda(r)\ge r_i r_j$, the objective is at least
$1/\prod_{h\ne i,j}r_h$, which diverges as all coordinates are
bounded above. Compactness of the closed constraint surface
therefore gives an interior minimizer.

At this minimizer choose $u,v$ as in Lemma~\ref{spectral}.
Stationarity of the logarithm in the variables $\log r_i$ gives
\[
 u_i^2+v_i^2-1+2\alpha l_i^2r_i^2=0.
\]
Summing yields $2-n+2\alpha d=0$, hence $2\alpha=1$.
Choose $Q$ with rows an orthonormal basis of $\{u,v\}^\perp$.
Since $Q^tQ=I-uu^t-vv^t$, its $i$th column has squared norm
$1-u_i^2-v_i^2=l_i^2r_i^2$. Thus $A=QR^{-1}$ has exactly the
prescribed column norms. It attains equality in both estimates.
Lemma~\ref{sign} now turns the resulting directions into an arc.

For equal lengths take $r_i=\sqrt{d/n}/L$. By symmetry and
\eqref{deriv}, $u_i^2+v_i^2=2/n$ for each $i$. The construction
therefore works directly at this tuple without first knowing it
minimizes the objective. Equation~\eqref{angle} gives
$\lambda=r_i^2\cot(\pi/(2n))$, proving the formula.
\end{proof}

\begin{corollary}
The normalized minimizing tuple in \eqref{formula} is unique.
Every positive solution of the stationarity equations with the
trace constraint gives that tuple.
\end{corollary}
\begin{proof}
Write $r_i=\exp x_i$. By homogeneity we may remove the constraint
and minimize
\[
 \log\lambda(e^x)-\sum_i x_i+
 \frac d2\log\left(\frac1d\sum_i l_i^2 e^{2x_i}\right).
\]
Adding the same constant to all $x_i$ leaves this unchanged.
Lemma~\ref{weighted} and its equality assertion express
$\lambda(e^x)$ as the maximum over orthonormal row frames of
positive sums $\sum_{i<j}c_{ij}\exp(x_i+x_j)$ with $c_{ij}\ge0$.
Each logarithm is convex by H\"older's inequality, hence their
maximum is convex. The last term is strictly convex modulo common
translations by the equality condition in the same inequality,
since all $l_i>0$. This gives uniqueness after normalization.
At a normalized tuple the gradient vanishes exactly when
$u_i^2+v_i^2-1+l_i^2r_i^2=0$ for all $i$.
\end{proof}

For instance, five unit segments in space give volume
$(5/3)^{3/2}\cot(\pi/10)/6$. The two missing rows can be taken as
\[
\sqrt{2/5}\,(\cos(k\pi/5))_{k=0}^4\qquad\text{and}\qquad
\sqrt{2/5}\,(\sin(k\pi/5))_{k=0}^4.
\]
Indeed the recurrence in
Lemma~\ref{spectral} has constant ratio $\exp(\mathrm i\pi/5)$.
Projecting the five coordinate vectors to the complementary
three-space, multiplying by $\sqrt{5/3}$ and reversing alternate
steps gives the required path, up to an overall isometry.

\section{Where universal signing ends}

\begin{theorem}\label{limit}
For $d\ge3$ and $n\ge d+3$ there are spanning lists of nonzero
vectors admitting no signing and ordering with all maximal minors
of one weak sign.
\end{theorem}
\begin{proof}
First take the six vectors
\[
 (0,\pm1,2),\quad(\pm1,2,0),\quad(2,0,\pm1)
\]
in dimension three. Write $[a,b,c]=\det(a,b,c)$. If $a,b$ are
the first two vectors after a successful ordering, the products
$[a,x,y][b,x,y]$ must have one weak sign over all pairs of the
other four vectors. Reversing $x,y$ changes neither product,
and signing the vectors changes all products by the same factor.

Cyclic coordinate permutations and independent coordinate signs
preserve the six lines. Up to these symmetries there are just two
kinds of unordered pairs, according as the zero coordinate agrees
or differs. For the latter, put the zeros in positions one and
three and choose the signs of coordinates one and three relative
to coordinate two. With $a=(0,1,2)$ the six products in the two
cases, listed in increasing order, are
\[
\begin{array}{c|rrrrrr}
 b=(0,-1,2)&-16&63&63&63&63&64\\
 b=(1,2,0)&-28&32&32&36&56&72 .
\end{array}
\]
Both rows contradict the necessary sign condition.

Embed these columns in the first three coordinates and add the
$d-3$ remaining coordinate vectors. Extra columns may be copies
of the first. Restrict any proposed ordering to the six original
columns and the $d-3$ added axes. Moving those axes to the end
in a chosen minor introduces a fixed sign for each selected
original column, determined by the number of added axes preceding
it. Absorb these signs into the six columns. The three-dimensional
contradiction applies again.
\end{proof}

Together with the cases in \cite{G}, this identifies the full
range of the sufficient hypothesis of Gori's Theorem 1.5.
The obstruction concerns a prescribed set of directions.
The optimization permits all directions of the given lengths,
so Theorem~\ref{limit} alone does not refute the conjecture beyond $d+2$. A subsequent paper \cite{counterexample} supplies counterexamples for $d\ge4$ and $n\ge d+3$.

\medskip
\noindent\textit{Formal verification.}
The Lean file \texttt{Item20Gale.lean} proves Lemma~\ref{sign}
in the form \texttt{sign\_order}. A minor is indexed by deleting
position $i$ and then position $j$ in the remaining list, with
$i<j+1$ in zero-based indices. The common sign is a scalar of
square one. The theorem \texttt{obstruction} checks both signs
of the triple products for every distinct pair of the six columns
using integer arithmetic. The geometric implications, optimization
and higher-dimensional obstruction are written arguments.

\section*{Research provenance}
Generative AI substantially assisted mathematical exploration, manuscript preparation and Lean formalization under the author's direction. The signing lemma and finite obstruction have supporting Lean proofs; the geometric and variational arguments are written proofs. Independent mathematical review is pending. The source collection is available at \url{https://github.com/pragyaangaur/discrete-geometry} and its archived snapshot at \href{https://doi.org/10.5281/zenodo.25339315}{10.5281/zenodo.25339315}.

\end{document}